\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\hypersetup{pdftitle={Local field control of irreversible Ising dynamics: current cycles and spatial obstructions},pdfauthor={Mark Gladden},pdfsubject={C138 / D50D-XH002-08}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\osc}{osc}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}

\title{Local field control of irreversible Ising dynamics:\\current cycles and spatial obstructions}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We study when an irreversible spin-flip generator can preserve Gibbs targets under independently varied site fields while retaining prescribed field inputs. For finite binary-spin systems, a positive stationary anchor admits such a continuation if and only if its net current is a real linear combination of configuration squares on reciprocal input pairs. Exact stationarity on a full finite Cartesian field grid suffices; no differentiability is required for necessity. A single-spin moment then detects mandatory inputs. For the northeast-directed square-lattice Ising dynamics, a reflected two-bond defect fixes the moment's sign away from an anti-diagonal at every finite positive ferromagnetic coupling. This excludes a volume-independent field radius on growing tori. Under the additional Dobrushin condition, each rate on an $L\times L$ torus requires $\Omega(L^2)$ field coordinates, reaching distance $\Omega(L)$. A directed chain supplies a complementary exact construction: extensive field access coexists with three-spin rate dependence, exponentially decaying distant sensitivity, and an optimal zero-field logarithmic rate response. With uniform control-neighborhood, overlap, rate, and one-flip energy bounds, the finite-grid argument also yields a volume-independent sector estimate. The results concern stationary families at fixed independent field patterns; the unrestricted uniform-field tangent problem in two dimensions remains open.
\end{abstract}
\vspace{0.6em}
]

\section{Introduction}\label{sec:intro}
A spin-flip rate can observe only nearby spins while depending on magnetic fields arbitrarily far away. This distinction matters when an irreversible dynamics is required to preserve a prescribed Gibbs law as its external parameters change. We ask which field coordinates each rate must use to remain stationary for every independently tilted target, while recovering a specified generator at zero field. Throughout, the fields are fixed parameters of a stationary family; the question does not concern tracking a changing distribution during a time-dependent protocol.

The directed Ising models of K\"unsch, Godr\`eche, Bray, and Pleimling provide concrete anchors~\cite{Kunsch1984,GodrecheBray2009,Godreche2013,GodrechePleimling2014}. K\"unsch's Example~5.2 gives a two-dimensional oriented exponential-rate model with Gibbs stationary measures~\cite{Kunsch1984}. In our convention a spin observes only its north and east neighbors. For the chain, Godr\`eche already distinguishes a Gibbs-preserving uniform-field perturbation from the difficulty of preserving a target with nonuniform fields~\cite[Secs.~2.3 and 6.1]{Godreche2011}. His dynamical response calculation need not preserve the nonuniformly perturbed Gibbs law. Our requirement is exact stationarity for each field pattern.

Two geometric and perturbative frameworks are especially close. De Carlo and Gabrielli construct irreversible Gibbs dynamics from positive configuration-cycle flows at a fixed target, including elementary spin-flip squares~\cite[Sec.~3.5]{DeCarloGabrielli2017}. Dembo and Deuschel construct Markov perturbations with exponentially tilted invariant laws~\cite{DemboDeuschel2010}. Here the anchor generator is prescribed in full, and each rate has a specified set of physical field inputs. These constraints lead to a converse question: which anchored currents admit such a stationary family? The elementary unrestricted and reversible continuations in Section~\ref{sec:model} locate that question within the established framework.

Our first result is an exact finite-dimensional answer. An anchor admits the prescribed field inputs if and only if its net current is a real linear combination of configuration squares on reciprocal input pairs. Necessity uses a signed finite-evaluation transform on the full Cartesian field grid, including simultaneous tilts; no differentiability is required. Sufficiency constructs a positive analytic family near zero through the prescribed anchor. The induced-subgraph form of the criterion gives a finite moment test.

A single-spin observable then supplies a simpler obstruction. In the northeast square-lattice model, weighting the Gibbs law by the flip rate reverses two bonds. Reflection across an anti-diagonal separates the resulting static model into conditional ferromagnets and proves the strict sign of the relevant moment away from that line. At every finite positive coupling this excludes a fixed field radius on all sufficiently large tori, even for competing rates that may observe all spins. Under the additional Dobrushin condition, a quantitative comparison requires each rate to access a positive fraction of the torus's field coordinates.

The directed chain supplies a constructive counterpart. Its exact minimum field count grows with the ring size, yet a positive stationary continuation retains three-spin dependence and has exponentially decaying distant rate sensitivity. Exact field support and the magnitude of field sensitivity are therefore distinct constraints. Finally, uniform bounds on field neighborhoods, overlap, rates, and one-flip energy changes give a volume-independent sector estimate and an integrated-covariance comparison.

The paper follows this progression: reciprocal currents in Section~\ref{sec:architecture}, the single-field witness in Section~\ref{sec:moment}, the two-dimensional obstruction in Section~\ref{sec:northeast}, the chain construction in Section~\ref{sec:chain}, and the uniform sector consequence in Section~\ref{sec:sector}. Detailed analytic proofs and the precise, limited formal-verification scope are collected in the appendices.

\section{Stationary currents and field access}\label{sec:model}
Let $V$ be a finite nonempty set of sites and $\Omega=\{-1,1\}^V$. Write $\sigma^i$ for the configuration with spin $i$ flipped. Fix a strictly positive probability $\mu$ and strictly positive rates $c_i^0(\sigma)$ such that
\begin{equation}\label{eq:generator}
 L_0f(\sigma)=\sum_{i\in V}c_i^0(\sigma)
       [f(\sigma^i)-f(\sigma)],\qquad \mu(L_0f)=0.
\end{equation}
The independent, dimensionless site fields specify the targets
\begin{equation}\label{eq:tilt}
\begin{aligned}
 \mu_h(\sigma)&=\frac{\mu(\sigma)e^{h\cdot\sigma}}{Z(h)},\\
 Z(h)&=\sum_{\sigma}\mu(\sigma)e^{h\cdot\sigma}.
\end{aligned}
\end{equation}
No pair-interaction assumption is needed until the Ising applications. Stationarity is required for every observable at each fixed field pattern.

Without a field-input restriction there is always the standard time-change continuation~\cite[Proposition~3.1]{DemboDeuschel2010}
\[
 c_i(\sigma;h)=e^{-h\cdot\sigma}c_i^0(\sigma).
\]
Indeed, $\mu_h(\sigma)c_i(\sigma;h)=\mu(\sigma)c_i^0(\sigma)/Z(h)$, so the stationary flows are scaled by a common constant. This family generally reads every field and spin. If the anchor is reversible, the simpler family $c_i^0(\sigma)e^{-h_i\sigma_i}$ preserves detailed balance and reads only the local field. Our problem is to retain the given irreversible anchor with a prescribed set of field inputs.

Choose sets $B_i\subseteq V$ with $i\in B_i$. A rate family respects these \emph{field-access sets} if $c_i(\sigma;h)$ depends on $h$ only through $h|_{B_i}$, for every fixed $\sigma$. The sets say nothing about which spins the rate may observe. Dependence through precomputed coefficients or messages still counts as dependence on the corresponding fields. Our count is a count of input coordinates influencing a rate, not a hardware-memory or communication-complexity bound. A continuation is \emph{anchored} if $c_i(\sigma;0)=c_i^0(\sigma)$.

Define the net stationary current and symmetric conductance by
\begin{equation}\label{eq:currents}
\begin{aligned}
 J_i(\sigma)&=\mu(\sigma)c_i^0(\sigma)
             -\mu(\sigma^i)c_i^0(\sigma^i),\\
 s_{\{\sigma,\sigma^i\}}&=\tfrac12\bigl[
       \mu(\sigma)c_i^0(\sigma)+\mu(\sigma^i)c_i^0(\sigma^i)\bigr].
\end{aligned}
\end{equation}
Then $J_i(\sigma^i)=-J_i(\sigma)$ and $\sum_iJ_i(\sigma)=0$ at every configuration. Detailed balance is $J=0$.

The \emph{reciprocal control graph} $H$ has vertex set $V$ and edge $\{i,j\}$ precisely when $j\in B_i$ and $i\in B_j$. A configuration square on $\{i,j\}$ is the four-step cycle
\begin{equation}\label{eq:square}
 \sigma\longrightarrow\sigma^i\longrightarrow
 \sigma^{ij}\longrightarrow\sigma^j\longrightarrow\sigma.
\end{equation}
All other spins stay fixed. Denote its oriented unit current by $\chi_C$. Throughout, linear combinations of these currents have real coefficients. They represent the \emph{net} current, rather than a positive decomposition of the full directed flow.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.9cm,y=0.85cm,>=Stealth,font=\small]
 \node[circle,draw=blue!45!black,fill=blue!5,minimum size=6mm] (i) at (0,0.8) {$i$};
 \node[circle,draw=blue!45!black,fill=blue!5,minimum size=6mm] (j) at (0,-0.8) {$j$};
 \draw[<->,thick,blue!45!black] (i)--(j);
 \node[align=center,font=\scriptsize] at (0,-1.65) {physical sites\\reciprocal access};
 \node[draw,rounded corners=1pt,fill=black!3,inner sep=3pt] (a) at (2.8,0.8) {$(+,+)$};
 \node[draw,rounded corners=1pt,fill=black!3,inner sep=3pt] (b) at (5.8,0.8) {$(-,+)$};
 \node[draw,rounded corners=1pt,fill=black!3,inner sep=3pt] (c) at (5.8,-0.8) {$(-,-)$};
 \node[draw,rounded corners=1pt,fill=black!3,inner sep=3pt] (d) at (2.8,-0.8) {$(+,-)$};
 \draw[->,thick,blue!45!black] (a)--node[above] {$i$} (b);
 \draw[->,thick,blue!45!black] (b)--node[right] {$j$} (c);
 \draw[->,thick,blue!45!black] (c)--node[below] {$i$} (d);
 \draw[->,thick,blue!45!black] (d)--node[left] {$j$} (a);
 \node[font=\scriptsize,align=center] at (4.3,-1.65) {configuration square\\all other spins fixed};
\end{tikzpicture}
\caption{A reciprocal field link between physical sites $i,j$ permits a configuration square with all exterior spins fixed. The right-hand graph has configurations as vertices, rather than physical lattice sites. Theorem~\ref{thm:architecture} characterizes admissible anchored currents by the real span of such permitted squares.}\label{fig:square}
\end{figure}

\section{Reciprocal field access}\label{sec:architecture}
\begin{theorem}[Reciprocal-square criterion]\label{thm:architecture}
For the finite system in Section~\ref{sec:model}, the following conditions are equivalent.
\begin{enumerate}
\item For some $a>0$, nonnegative anchored rates respecting the sets $B_i$ are stationary for $\mu_h$ at every $h\in\{0,a\}^V$.
\item On some open cube about zero, strictly positive real-analytic anchored rates respecting the same sets are stationary for $\mu_h$.
\item $J$ belongs to the real span of configuration-square currents whose active pairs are edges of $H$.
\end{enumerate}
The analytic family may be chosen as
\begin{equation}\label{eq:synthesis}
\begin{aligned}
 c_i(\sigma;h)=e^{-h_i\sigma_i}\biggl[c_i^0(\sigma)
 &+\sum_{j:\{i,j\}\in H}a_{ij}(\sigma)\\[-2pt]
 &\qquad\times(e^{-h_j\sigma_j}-1)\biggr].
\end{aligned}
\end{equation}
Its positive field cube need not have a size uniform in $|V|$.
\end{theorem}
The grid in condition 1 is the \emph{full Cartesian grid}: stationarity must hold at all simultaneous choices of the field coordinates. Separate one-site tests supply useful necessary conditions, but are not the hypothesis of this characterization.

One-way field links cannot enlarge the set of admissible anchors. For example, field reads forming a directed loop of at least three sites, with no reverse links, have an empty reciprocal graph; every admissible anchor is then reversible. Conversely, reciprocal pairs do not make every stationary anchor admissible: its particular current must lie in the permitted span.

\subsection{Separating the field coordinates}
For a function of one field coordinate let $E_t$ mean evaluation at $t$, and set
\begin{equation}\label{eq:duals}
 \lambda_+=\frac{E_a-e^{-a}E_0}{e^a-e^{-a}},
 \qquad
 \lambda_-=\frac{e^aE_0-E_a}{e^a-e^{-a}}.
\end{equation}
For $s,t\in\{-1,1\}$,
\begin{equation}\label{eq:dual-identities}
 \lambda_s[e^{th}]=\one_{\{s=t\}},\qquad
 \lambda_++\lambda_-=E_0.
\end{equation}
The second identity holds on arbitrary functions, including the field-dependent rates. These signed functionals are algebraic probes; they are not probability distributions on fields.

Use the unnormalized tilted current
\begin{equation}\label{eq:tilted-current}
\begin{aligned}
 J_i(\sigma;h)={}&\mu(\sigma)e^{h\cdot\sigma}c_i(\sigma;h)\\
 &-\mu(\sigma^i)e^{h\cdot\sigma^i}c_i(\sigma^i;h).
\end{aligned}
\end{equation}
The common partition function cancels from global balance. For each $\tau\in\Omega$, apply $\Lambda_\tau=\bigotimes_{j\in V}\lambda_{\tau_j}$ to the field coordinates and call the result $J^\tau$. Each tagged current remains antisymmetric and divergence free, because the functionals do not depend on the varying spin argument. Also
\begin{equation}\label{eq:tagged}
\begin{gathered}
 \sum_\tau J^\tau=J,\\
 J_i^\tau(\sigma)\ne0\ \Longrightarrow\
       \{j:\sigma_j\ne\tau_j\}\subseteq B_i.
\end{gathered}
\end{equation}
For $j\notin B_i$, both terms of \eqref{eq:tilted-current} contain only the field factor $e^{h_j\sigma_j}$ in that coordinate. Equation~\eqref{eq:dual-identities} removes it unless $\sigma_j=\tau_j$.

\subsection{Elimination using permitted squares}
Fix $\tau$ and identify configurations with disagreement sets $S=\{j:\sigma_j\ne\tau_j\}$. Orient an $i$-edge downward, from $S$ to $S\setminus\{i\}$. Its tagged current can be nonzero only if
\begin{equation}\label{eq:taggraph}
 i\in S\subseteq B_i.
\end{equation}
Process vertices in decreasing order of $|S|$. When vertex $S$ is reached, all edges to larger sets have zero residual current. Its possible downward directions are
$I(S)=\{i\in S:S\subseteq B_i\}$. If their residual currents are $f_i$, conservation gives $\sum_{i\in I(S)}f_i=0$.

If $I(S)$ is empty there is nothing to do. Otherwise choose a pivot $p\in I(S)$. For each $i\ne p$ in $I(S)$, subtract $f_i$ times the square
\[
 S\to S\setminus\{i\}\to S\setminus\{i,p\}
 \to S\setminus\{p\}\to S.
\]
All four edges obey \eqref{eq:taggraph}, since $S\subseteq B_i\cap B_p$. The $i$-current is removed and the pivot current changes by $f_i$; conservation removes the pivot after all other directions are processed. New residual edges have smaller upper sets. Induction eliminates the entire current. Moreover $i,p\in B_i\cap B_p$, so each square uses a reciprocal pair. Applying this procedure to all tags proves necessity in Theorem~\ref{thm:architecture}. A generic square basis of the full configuration cube would not suffice: it might use prohibited pairs.

\subsection{Synthesis through the specified anchor}
Suppose $J=\sum_Cw_C\chi_C$ is a permitted square representation. If $C$ acts on $\{i,j\}$, let $\zeta_C$ denote its fixed outside configuration and set
\begin{equation}\label{eq:tilted-squares}
 J^h=\sum_Cw_C
       e^{\sum_{k\notin\{i,j\}}h_k\zeta_{C,k}}\chi_C.
\end{equation}
Each multiplier is constant around its square, so $J^h$ is divergence free. Set
$s_e^h=s_e e^{\sum_{k\ne i}h_k\sigma_k}$ on the $i$-edge $e=\{\sigma,\sigma^i\}$ and define $Q_i^h(\sigma)=s_e^h+J_i^h(\sigma)/2$. Division by $\mu(\sigma)e^{h\cdot\sigma}$ gives \eqref{eq:synthesis}, with
\begin{equation}\label{eq:aij}
 a_{ij}(\sigma)=\frac{1}{2\mu(\sigma)}
      \sum_{C\text{ on }\{i,j\}}w_C\chi_{C,i}(\sigma).
\end{equation}
At zero, $Q_i^0=\mu c_i^0$. Positivity of every anchor rate and finiteness give a common open cube on which all constructed rates are positive. This proves sufficiency; the implication from the analytic cube to a sufficiently small grid is immediate. Neither the coefficients $a_{ij}$ nor the individual square contributions must be nonnegative.

\subsection{A moment test on induced control graphs}\label{sec:walsh}
For $S\subseteq V$ write $\sigma_S=\prod_{j\in S}\sigma_j$ and use the counting-measure Walsh coefficients
$\widehat J_i(S)=2^{-|V|}\sum_\sigma\sigma_SJ_i(\sigma)$.
Antisymmetry forces $\widehat J_i(S)=0$ unless $i\in S$. The square criterion is equivalent to
\begin{equation}\label{eq:walsh-criterion}
 \sum_{i\in K_0}\widehat J_i(S)=0
 \quad\text{for every component }K_0\text{ of }H[S]
\end{equation}
for every nonempty $S\subseteq V$. Indeed a square on $\{i,j\}$ with arbitrary outside-dependent coefficient has components $J_i=\sigma_i\sigma_jg$, $J_j=-J_i$. At support $S$ it contributes a multiple of the coordinate vector $e_i-e_j$. These vectors span exactly the vectors with zero sum on every component of $H[S]$. Fourier inversion proves both directions. Finally, for $i\in S$,
\begin{equation}\label{eq:moment-walsh}
 \widehat J_i(S)=2^{1-|V|}\E_\mu[\sigma_Sc_i^0].
\end{equation}
Spin-monomial expansions of balance equations are standard~\cite[Sec.~2]{deOliveira2011}; here the field-input restriction becomes a separate zero-sum condition on each component of $H[S]$. Thus global connectivity of $H$ is insufficient: its induced graphs enter separately. The dimension of the admissible current space is
$\sum_{\varnothing\ne S\subseteq V}(|S|-k(H[S]))$, where $k$ counts components. We use this as an algebraic diagnostic, without claiming a new general cube-homology formula.

\section{A single-field stationarity witness}\label{sec:moment}
The full current characterization can be costly to check. A one-observable test often detects a prohibited field immediately. For this section suppose that the anchor law is invariant under global spin reversal. Define
\begin{equation}\label{eq:moment}
 M_{ij}=\E_\mu[\sigma_i\sigma_jc_i^0],
 \qquad a_i=\E_\mu c_i^0>0.
\end{equation}
Since $L_0\sigma_i=-2\sigma_ic_i^0$, stationarity gives $\E_\mu[\sigma_ic_i^0]=0$. Spin symmetry gives the exact one-field target
\begin{equation}\label{eq:affine-tilt}
 \mu_{se_j}(\sigma)=\mu(\sigma)(1+\tanh(s)\sigma_j).
\end{equation}

\begin{lemma}[Finite-amplitude response]\label{lem:moment}
Let $d_k$ be any replacement rates. If $d_i=c_i^0$ pointwise, then
\begin{equation}\label{eq:ignored-drift}
 \E_{\mu_{se_j}}[L_d\sigma_i]=-2\tanh(s)M_{ij}.
\end{equation}
If instead $d$ is stationary for $\mu_{se_j}$, then
\begin{equation}\label{eq:cost}
\begin{aligned}
 \E_{\mu_{se_j}}[\sigma_i(d_i-c_i^0)]
      &=-\tanh(s)M_{ij},\\
 \E_{\mu_{se_j}}|d_i-c_i^0|
      &\ge|\tanh(s)M_{ij}|.
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Apply \eqref{eq:affine-tilt} to $\sigma_ic_i^0$ and use its zero anchor mean. Only the $i$th rate enters $L_d\sigma_i$. Replacement stationarity then gives the first identity in \eqref{eq:cost}; the triangle inequality and $|\sigma_i|=1$ give the second.
\end{proof}

Thus $M_{ij}\ne0$ forces $j\in B_i$ for any continuation admitting a nonzero single-site field at $j$. Other rates may change arbitrarily. Neither differentiability nor a restriction on spin dependence is needed. Since $M_{ii}=a_i>0$, the local field itself is mandatory. A vanishing pair moment is only a silent witness, not a sufficient condition for omitting that field.

For a positive differentiable continuation, define its logarithmic rate response by
$u_{ij}=\partial_{h_j}\log c_i|_0$ and
$\nu_i=\mu c_i^0/a_i$. Differentiation of the stationary moment yields
\begin{equation}\label{eq:logresponse}
\begin{gathered}
 \E_{\nu_i}[\sigma_i u_{ij}]=-\frac{M_{ij}}{a_i},\\
 \norm{u_{ij}}_{L^p(\nu_i)}\ge\frac{|M_{ij}|}{a_i}
 \quad(1\le p\le\infty).
\end{gathered}
\end{equation}
In infinite volume, these formulas require the indicated expectations and differentiation to be justified; supremum-norm differentiability of the relevant rate is sufficient for a single-site tilt. The finite-amplitude statements avoid that requirement. The supplied formal companion verifies the finite version of Lemma~\ref{lem:moment}; the model-specific nonzero moments below are separate analytic inputs.

\section{A spatial obstruction in two dimensions}\label{sec:northeast}
\subsection{The established anchor}
On the square lattice let $E=(1,0)$, $N=(0,1)$, $W=-E$, and $S=-N$. At $0<K<\infty$, the zero-field Ising weight on a periodic $L\times L$ torus is
$\mu_L(\sigma)\propto\exp(K\sum_{\langle x,y\rangle}\sigma_x\sigma_y)$.
The directed rates and their zero-field adjoints are
\begin{equation}\label{eq:ne-rates}
\begin{aligned}
 c_x^+(\sigma)&=e^{-2K\sigma_x(\sigma_{x+E}+\sigma_{x+N})},\\
 c_x^-(\sigma)&=e^{-2K\sigma_x(\sigma_{x+W}+\sigma_{x+S})}.
\end{aligned}
\end{equation}
Both preserve $\mu_L$. We use the time scale of Godr\`eche and Bray's exponential form~\cite[Eq.~(3.14)]{GodrecheBray2009}, also given in Godr\`eche~\cite[Eq.~(4.14)]{Godreche2013}. The north/east model is therefore credited to that literature, including its earlier origin in K\"unsch's work. We also consider
\begin{equation}\label{eq:mixture}
 c_x^v=\frac{1+v}{2}c_x^+
       +\frac{1-v}{2}c_x^-,\qquad -1\le v\le1.
\end{equation}
This is the usual directional interpolation, up to the chosen overall time scale~\cite{GodrechePleimling2014}.

Let $\mu$ be the spin-symmetric infinite-volume zero-field Gibbs state. It is the common local limit of free square boxes and periodic square tori. At low temperature this selects the equal mixture of the plus and minus states. Define
\begin{equation}\label{eq:Q}
\begin{aligned}
 a_K&=\E_\mu c_0^+,\qquad
 M_z=\E_\mu[\sigma_0\sigma_zc_0^+],\\
 Q_z&=M_z/a_K,\qquad
 \beta_K=\frac{\tanh(2K)}{(1+e^{8K})^2}.
\end{aligned}
\end{equation}
The symbol $\beta_K$ denotes a lower-bound constant, not inverse temperature.

\begin{table*}[t]
\centering\small
\caption{Domains of the northeast Ising conclusions. The free boxes are auxiliary static systems. Field requirements concern exact stationary continuations of the prescribed anchor with $v\ne0$. A zero witness on the noncentral anti-diagonal does not establish that those fields can be omitted.}\label{tab:spatial-scope}
\begin{tabularx}{\textwidth}{@{}p{0.23\textwidth}p{0.20\textwidth}X@{}}
\toprule
Setting & Coupling and limit & Established conclusion\\
\midrule
Reflection-symmetric free boxes & $0<K<\infty$ & Static defect sign and a lower bound uniform in box size; no stationarity claim for directed free-boundary rates.\\[3pt]
Symmetric infinite-plane state & $0<K<\infty$ & Every off-anti-diagonal field and the rate's own field are mandatory.\\[3pt]
Periodic $L\times L$ tori & Fixed $z$, then $L\to\infty$; all $K>0$ & Nonzero off-anti-diagonal moments at each fixed displacement eventually exclude every fixed field radius.\\[3pt]
Periodic tori, growing diamond & $4\tanh K<1$; $\|z\|_1\le R_L$ & Each rate requires at least $N_L=\Omega(L^2)$ fields, reaching $R_L=\Omega(L)$.\\
\bottomrule
\end{tabularx}
\end{table*}

\begin{theorem}[Spatial sign and mandatory fields]\label{thm:ne}
\emph{Static sign.} For $z=(x,y)\ne0$ in the symmetric infinite-plane state,
\begin{equation}\label{eq:sign}
\begin{gathered}
 \sgn Q_z=-\sgn(x+y),\\
 |Q_z|\ge\beta_K^{\|z\|_1}\quad\text{if }x+y\ne0.
\end{gathered}
\end{equation}
On the anti-diagonal $Q_z=0$ for $z\ne0$, while $Q_0=1$.

\emph{Field requirement.} For every fixed $v\ne0$, any stationary continuation of \eqref{eq:mixture} through the finite-support targets
\begin{equation}\label{eq:infinite-tilt}
 \mu_h(d\sigma)=\frac{e^{\sum_jh_j\sigma_j}}
                       {\mu(e^{\sum_jh_j\sigma_j})}\mu(d\sigma)
\end{equation}
must let the rate at $i$ depend on each field at $i+z$ with $z_1+z_2\ne0$, and on its own field. For every proposed fixed field radius $R$, the corresponding torus continuation is impossible once $L$ is sufficiently large (depending on $R$ and $K$). These necessities allow unrestricted spin dependence and arbitrary changes to every other rate.
\end{theorem}

\subsection{A two-bond defect and its reflection}
Work first in a free square $\Lambda=[-m,m]^2$. Weighting its ordinary Ising law by $c_0^+$ reverses exactly the east and north bonds incident to the origin:
\begin{equation}\label{eq:defect}
 \nu_\Lambda=\frac{c_0^+\mu_\Lambda}{\E_{\mu_\Lambda}c_0^+},
 \qquad
 Q_z^\Lambda=\E_{\nu_\Lambda}[\sigma_0\sigma_z].
\end{equation}
This is the standard disorder insertion by bond-sign reversal, originating with Kadanoff and Ceva~\cite{KadanoffCeva1971}; a directly inspected modern formulation is Hongler, Kyt\"ol\"a, and Viklund~\cite[Sec.~3.3.1]{HonglerKytolaViklund2013}. The algebraic reweighting is used here at arbitrary positive $K$, without importing their critical scaling conclusions.

Let $\theta(x,y)=(-y,-x)$, $B=\{x+y=0\}$, and $H_-=\{x+y<0\}$. For $x\in H_-\cap\Lambda$ put
\begin{equation}\label{eq:uw}
 u_x=(\sigma_x+\sigma_{\theta x})/2,\qquad
 w_x=(\sigma_x-\sigma_{\theta x})/2,
\end{equation}
and write $\eta_b=\sigma_b$ on $B$. Exactly one of $u_x,w_x$ is nonzero, with value $\pm1$. Reflection pairs the bonds; there are no nearest-neighbor edges within $B$ or directly between the two open half-planes. The defect exponent is
\begin{equation}\label{eq:folded-energy}
\begin{aligned}
 &2K\!\!\sum_{\langle x,y\rangle\subset H_-\cap\Lambda}
                    (u_xu_y+w_xw_y)\\
 &\quad+2K\!\!\sum_{\substack{x\in H_-\cap\Lambda,\ b\in B\cap\Lambda\setminus\{0\}\\x\sim b}}
                    u_x\eta_b
       +2K\eta_0(w_W+w_S).
\end{aligned}
\end{equation}
Duplicate-spin variables and reflection inequalities are established techniques. The sum/difference transformation is due to Percus, as credited and developed by Lebowitz~\cite{Lebowitz1974}; Klein and Yang use it for antiferromagnetic correlations, while Aizenman et al.\ give a modern account of reflection comparisons~\cite{KleinYang1989,Aizenman2019}. The useful feature here is the last term: the defect attaches the origin to the difference-spin graph.

Condition on the occupation set $\mathcal V=\{x\in H_-\cap\Lambda:w_x\ne0\}$. Define $G_w(\mathcal V)$ to have vertices $\mathcal V\cup\{0\}$, all nearest-neighbor edges within $\mathcal V$, and the edges $\{0,W\}$ and $\{0,S\}$ when their nonorigin endpoint lies in $\mathcal V$. The complementary graph $G_u(\mathcal V)$ contains the unoccupied sites of $H_-\cap\Lambda$ and the nonorigin sites of $B\cap\Lambda$, with precisely the edges in the $u$ terms of \eqref{eq:folded-energy}. Retain isolated vertices in both graphs.

At fixed $\mathcal V$, \eqref{eq:uw} is a bijection between the original spins and the two sets of signs. The exponent separates into two zero-field ferromagnetic energies with coupling $2K$, so the conditional law is a product. Consequently, for $z\in H_-\cap\Lambda$,
\begin{equation}\label{eq:positive-representation}
 Q_z^\Lambda=
 \E_{\nu_\Lambda}\!\left[\one_{\{z\in\mathcal V\}}
       \langle\eta_0w_z\rangle_{G_w(\mathcal V),\,2K}\right]\ge0.
\end{equation}
The inner average is over the signs at fixed occupation set; the outer expectation averages that set under the defect measure. The $u$ contribution is zero because $\eta_0$ belongs to the independent, spin-symmetric $w$ graph. At $\theta z$ the $w$ contribution has the opposite sign, while all nonorigin sites of $B$ belong to the $u$ graph. This proves the non-strict signs and zeros. Figure~\ref{fig:defect} displays the geometry.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.8cm,y=0.8cm,font=\small]
 \fill[blue!4] (-3.35,-3.35)--(3.35,-3.35)--(-3.35,3.35)--cycle;
 \fill[red!4] (-3.35,3.35)--(3.35,-3.35)--(3.35,3.35)--cycle;
 \foreach \x in {-3,...,3}{
   \draw[black!15] (\x,-3)--(\x,3);
   \draw[black!15] (-3,\x)--(3,\x);
 }
 \draw[dashed,black!65] (-3.35,3.35)--(3.35,-3.35);
 \foreach \x in {-3,...,3}{
  \foreach \y in {-3,...,3}{
   \pgfmathtruncatemacro{\side}{\x+\y}
   \ifnum\side<0
    \fill[blue!65!black] (\x,\y) circle (1.1pt);
   \else\ifnum\side>0
    \fill[red!65!black] (\x,\y) circle (1.1pt);
   \else
    \draw[black!60,fill=white] (\x,\y) circle (1.5pt);
   \fi\fi
  }
 }
 \draw[very thick,red!70!black] (0,0)--(1,0);
 \draw[very thick,red!70!black] (0,0)--(0,1);
 \fill[black] (0,0) circle (2.1pt);
 \node[fill=white,inner sep=1pt,below left=2pt] at (0,0) {$0$};
 \node[fill=white,inner sep=1pt,right=2pt] at (1,0) {$E$};
 \node[fill=white,inner sep=1pt,above=2pt] at (0,1) {$N$};
 \node[fill=white,inner sep=2pt,text=blue!65!black] at (-2,-2) {$Q_z>0$};
 \node[fill=white,inner sep=2pt,text=red!65!black] at (2,2) {$Q_z<0$};
 \node[font=\scriptsize,fill=white,inner sep=1.5pt,rotate=-45] at (-2.45,2.45) {$Q_z=0$};
 \node[font=\scriptsize,align=center] at (0,-4.0) {$x+y=0$ is the reflection line;\\the origin has $Q_0=1$};
\end{tikzpicture}
\caption{The static two-bond defect used to evaluate the northeast rate-weighted moment. Red bonds have coupling $-K$; all other nearest-neighbor bonds have coupling $K$. Reflection across $x+y=0$ exchanges the two half-planes. The signs refer to $Q_z$ in infinite volume and in reflection-symmetric free squares, not to every finite torus. The origin has $Q_0=1$. The noncentral zero line is a silent field witness, not a proved set of optional inputs.}\label{fig:defect}
\end{figure}

To obtain strictness, take a shortest path of length $d=\|z\|_1$ from $0$ to $z\in H_-$, with every nonorigin site in $H_-$. Negative coordinate steps followed by positive ones give such a path. Every specified spin value in the defect measure, conditionally on all others, has probability at least $p_K=(1+e^{8K})^{-1}$. The same lower bound holds after only some other spins are revealed, by averaging the full conditional probabilities. Specify $\sigma_x=+1$ and $\sigma_{\theta x}=-1$ at each of the $d$ nonorigin path sites. These are $2d$ distinct spins. Successive revelation gives an event of probability at least $p_K^{2d}$, placing the path in $\mathcal V\cup\{0\}$. Ferromagnetic correlation monotonicity~\cite{Griffiths1967,KellySherman1968} bounds the conditional correlation below by that of the isolated path, $(\tanh(2K))^d$. Hence $Q_z^\Lambda\ge\beta_K^d$, uniformly in the box.

\subsection{The infinite and periodic limits}
The Aizenman--Higuchi classification identifies every two-dimensional zero-field Gibbs state as a mixture of the plus and minus states. We use the account and finite-volume formulation of Coquille and Velenik~\cite{CoquilleVelenik2012}. At $K=K_c$, critical uniqueness identifies the two states; see Aizenman, Duminil-Copin, and Sidoravicius~\cite[Theorem~1.2 and the planar application following Corollary~1.5]{AizenmanDuminilCopinSidoravicius2015}. Every local subsequential limit of free squares or periodic tori is spin symmetric, so both sequences converge to the same $\mu$. The observables in \eqref{eq:Q} are bounded and local, and $e^{-4K}\le c_0^+\le e^{4K}$. The free-box bound therefore survives in the limit, while $M_z^{(L)}\to M_z$ for each fixed $z$.

Zero-field stationarity on cylinder observables passes from the periodic systems to $\mu$, since the anchor rates are bounded and spin local. In the infinite-volume necessity statement, any proposed continuation is required to satisfy the weak stationary identity on cylinder observables with integrable rate terms. No existence theorem for arbitrary nonlocal replacement dynamics is assumed. A change of variable $\sigma\mapsto\sigma^0$, using the Gibbs conditional ratio, gives
\begin{equation}\label{eq:adjoint-moments}
\begin{gathered}
 \E_\mu c_0^-=a_K,\\
 \E_\mu[\sigma_0\sigma_zc_0^-]=-M_z\quad(z\ne0).
\end{gathered}
\end{equation}
The mixed-anchor remote moment is thus $vM_z$; its central moment is $a_K$. Lemma~\ref{lem:moment} proves the infinite-volume field requirement. For a proposed torus field radius $R$, fix $z=(R+1,0)$ and then let $L$ grow. The limiting nonzero moment makes $M_z^{(L)}\ne0$ for all sufficiently large $L$, so that field cannot be omitted. No limit of the competing generators is needed.

The free squares above are auxiliary equilibrium systems; we do not assert stationarity of the unmodified directed rates with free boundaries. Nor do we assert the sign rule at arbitrary separations on every torus: a $4\times4$ torus has $M_{(2,0)}^{(4)}=0$ by wraparound symmetry. The fixed-displacement limiting argument is essential.

\subsection{An extensive field count at high temperature}
\begin{theorem}[Mandatory torus neighborhood]\label{thm:count}
Suppose $\delta_K=4\tanh K<1$, and let
\begin{equation}\label{eq:radius}
\begin{aligned}
 a&=-\log\delta_K,\qquad b_K=-\log\beta_K,\\
 C_K&=\frac{8e^{8K}}{1-\delta_K},\\
 R_L&=\max\left\{0,\left\lfloor
       \frac{a\lfloor L/2\rfloor-\log(2C_K)}{a+b_K}
                      \right\rfloor\right\}.
\end{aligned}
\end{equation}
For every fixed $v\ne0$ and all sufficiently large $L$ with $1\le R_L<\lfloor L/2\rfloor-1$, an anchored stationary continuation under nonzero single-site field probes must let every rate depend on at least
\begin{equation}\label{eq:fieldcount}
 N_L=1+2R_L(R_L+1)-2\lfloor R_L/2\rfloor
\end{equation}
field coordinates, including fields at torus graph distance $R_L$. In particular, $R_L=\Omega(L)$ and $N_L=\Omega(L^2)$.
\end{theorem}

The classical Dobrushin comparison method~\cite[Sec.~2.3]{RebeschiniVanHandel2014} gives, for $1\le\|z\|_1\le r<\lfloor L/2\rfloor-1$,
\begin{equation}\label{eq:comparison}
 |M_z^{(L)}-M_z|
 \le\frac{8e^{4K}}{1-\delta_K}
            \delta_K^{\lfloor L/2\rfloor-r}.
\end{equation}
Appendix~\ref{app:comparison} derives this estimate from one-site conditional couplings, including its boundary distance. On the other hand, \eqref{eq:sign} gives
$|M_z|\ge e^{-4K}\beta_K^r$ off the anti-diagonal. The radius in \eqref{eq:radius} makes the comparison error at most half this lower bound. The radius-$R_L$ diamond has $1+2R_L(R_L+1)$ sites; excluding its noncentral anti-diagonal sites gives \eqref{eq:fieldcount}.

For example, $e^{2K}=6/5$ and $L=1000$ give $R_L=100$ and $N_L=20\,101$. This evaluates a conservative theorem bound; it does not enumerate a million-spin system or identify the optimal field count. The extensive conclusion is restricted to $4\tanh K<1$. The fixed-radius obstruction in Theorem~\ref{thm:ne} holds at every $K>0$, including criticality.

\subsection{Response and cycle consequences}
Equation~\eqref{eq:logresponse} gives the necessary mean logarithmic response
\begin{equation}\label{eq:ne-response}
\begin{gathered}
 \E_{\nu_0^v}[\sigma_0u_{0z}]
 =\begin{cases}-1,&z=0,\\-vQ_z,&z\ne0,\end{cases}
 \\ \nu_0^v=\mu c_0^v/a_K.
\end{gathered}
\end{equation}
Thus the distant $L^p(\nu_0^v)$ response is at least
$|v|\beta_K^{\|z\|_1}$ off the anti-diagonal. This proves nonvanishing, not a sharp decay length or critical power law.

For $z\ne0$ off the anti-diagonal, if the field $se_z$ is ignored, its exact target drift is $-2v\tanh(s)M_z$. If that perturbed generator has a stationary law $\lambda$, then
\begin{equation}\label{eq:tv-bound}
 \TV(\lambda,\mu_{se_z})
 \ge\frac{|v\tanh(s)M_z|}{2e^{4K}}
 \ge\tfrac12|v\tanh(s)|e^{-8K}\beta_K^{\|z\|_1}.
\end{equation}
The convention is $\TV=\frac12\|\lambda-\mu_{se_z}\|_1$, or its measure analogue. The first inequality follows from the stationary expectation of $L\sigma_0$ and $\|L\sigma_0\|_\infty\le2e^{4K}$. The finite-torus version uses $M_z^{(L)}$. This witness does not say that small approximate errors are impractical.

The same moments obstruct bounded spatial support of signed current cycles. Orient an $i$-edge from $\sigma_i=1$ to $\sigma_i=-1$. Pairing its two configurations gives
\begin{equation}\label{eq:cycle-moment}
 \E_{\mu_L}[\sigma_i\sigma_jc_i^v]
       =\sum_{e\text{ an }i\text{-edge}}\sigma_j(e)J_e
       \quad(j\ne i).
\end{equation}
A cycle contributes zero unless it flips both $i$ and $j$: otherwise $\sigma_j$ is constant along its $i$-flips and their signed increments sum to zero. Since the left side is nonzero at arbitrarily distant fixed displacements for sufficiently large tori, no signed-cycle representation can have a volume-independent bound on the spatial diameter of all active-site sets. Theorem~\ref{thm:count} forces some cycles to span $R_L$ in its high-temperature regime. This is not a proof that the sector norm diverges; the cycle criterion used for \eqref{eq:sector} is sufficient, and a converse sector theorem is not established.

\section{A chain: extensive access and small sensitivity}\label{sec:chain}
The one-dimensional comparison separates a large number of nonzero field dependencies from a large sensitivity to distant fields. On a ring of $n\ge3$ sites, take the established directed-chain anchor~\cite{Godreche2011,Godreche2013}
\begin{equation}\label{eq:chainrate}
 c_i^0=\frac{\alpha}{2}
 \left[1-\gamma\sigma_i
       \bigl(p\sigma_{i-1}+(1-p)\sigma_{i+1}\bigr)\right],
\end{equation}
where $\alpha>0$, $0<K<\infty$, $0\le p\le1$, $t=\tanh K$, $\gamma=\tanh(2K)$, and $v=1-2p\ne0$. The target is
$\mu_h\propto\exp(K\sum_i\sigma_i\sigma_{i+1}+\sum_i h_i\sigma_i)$.
This is the $\delta=0$ solvability line in the broader Gibbsian chain classification of Godr\`eche and Luck~\cite[Secs.~2--3]{GodrecheLuck2015}, with $p$ restricted to $[0,1]$. The theorem below concerns this specified anchor family. Godr\`eche's uniform-field continuation~\cite[Eq.~(2.22)]{Godreche2011} motivates the question: can arbitrary independent fields be accommodated while keeping the spin support local?

\subsection{The minimum number of fields}
The equilibrium correlation and rate-weighted moment are
\begin{equation}\label{eq:chainmoments}
\begin{aligned}
 C_r&=\frac{t^r+t^{n-r}}{1+t^n},\\
 M_r&=\frac{\alpha\gamma v}{4}
       \frac{(t^2-1)(t^{r-1}-t^{n-r-1})}{1+t^n},
       \qquad 1\le r<n.
\end{aligned}
\end{equation}
The first expression follows from the two surviving paths in the ring's high-temperature expansion. Inserting \eqref{eq:chainrate}, and using
$2C_r=\gamma(C_{r-1}+C_{r+1})$, gives the second. It vanishes only at the antipode of an even ring. Lemma~\ref{lem:moment} therefore forces every non-antipodal field and the local field.

This necessity is sharp. For odd $n$, the complete reciprocal graph admits every stationary current by \eqref{eq:walsh-criterion}. For even $n$, take the complete graph with the antipodal perfect matching removed. Every induced subgraph on at least three vertices is connected. Its only additional component conditions are the antipodal two-site moments, which vanish in \eqref{eq:chainmoments}. Theorem~\ref{thm:architecture} gives a positive analytic continuation. Thus the exact minimum per rate, including the local field, is
\begin{equation}\label{eq:ring-minimum}
 b_{\min}(n)=
 \begin{cases}n,&n\text{ odd},\\n-1,&n\text{ even}.\end{cases}
\end{equation}
This finite-volume synthesis alone does not guarantee a uniform field cube or local spin dependence.

\subsection{A positive continuation with local spin dependence}
There is also a more explicit continuation, which generally uses more fields than the minimum architecture on even rings.
\begin{theorem}[Directed-chain continuation]\label{thm:chain}
For \eqref{eq:chainrate}, there are strictly positive, real-analytic rates for every $h\in\R^n$, anchored at $c^0$, stationary for $\mu_h$, and depending on only the three spins $\sigma_{i-1},\sigma_i,\sigma_{i+1}$. On every bounded field cube their upper and lower rate bounds are uniform in $n$. For $j\ne i$,
\begin{equation}\label{eq:chain-tail}
 |\partial_{h_j}c_i|\le C_*t^{d(i,j)-1},
\end{equation}
with $C_*$ depending only on $K,\alpha,p$.
At zero field,
\begin{equation}\label{eq:chain-response}
\begin{aligned}
 \partial_{h_j}\log c_i|_0&=\sigma_i\rho_{j-i},\\
 \rho_0&=-1,\qquad
 \rho_r=v\,\frac{t^r-t^{n-r}}{1-t^n}\quad(1\le r<n).
\end{aligned}
\end{equation}
This derivative simultaneously attains every coordinatewise lower bound in \eqref{eq:logresponse}, in every $L^q(\nu_i)$ norm, $1\le q\le\infty$.
\end{theorem}

Appendix~\ref{app:chain} supplies the construction. Its stationarity mechanism has two parts. The deterministic messages
\[
\begin{aligned}
 U_i&=\operatorname{atanh}\!\bigl(t\tanh(h_{i+1}+U_{i+1})\bigr),\\
 W_i&=\operatorname{atanh}\!\bigl(t\tanh(h_{i-1}+W_{i-1})\bigr)
\end{aligned}
\]
contract by at most $t<1$. Their transfer-projector identity produces an imbalance $D_i(\sigma;h)$ satisfying
\begin{equation}\label{eq:chain-balance-mechanism}
 \sum_iD_i=0,\qquad
 D_i(\sigma;h)+r_i^h(\sigma)D_i(\sigma^i;h)=0,
\end{equation}
where $r_i^h(\sigma)=\mu_h(\sigma^i)/\mu_h(\sigma)$. The second identity is as essential as the first: it is the compatibility with the conditional Gibbs weights.

Next choose the positive geometric traffic
$g_i=\sqrt{c_i^0c_i^{*,0}}e^{-h_i\sigma_i}$, where $c_i^{*,0}$ is the zero-field adjoint rate. It obeys $g_i(\sigma^i;h)=g_i(\sigma;h)/r_i^h(\sigma)$. The positive completion
\begin{equation}\label{eq:positive-rate}
 c_i(\sigma;h)=\frac{D_i(\sigma;h)+\sqrt{D_i(\sigma;h)^2+4g_i(\sigma;h)^2}}{2}
\end{equation}
therefore satisfies
\begin{equation}\label{eq:chain-rate-balance-main}
 c_i(\sigma;h)-r_i^h(\sigma)c_i(\sigma^i;h)=D_i(\sigma;h).
\end{equation}
Summing gives exact finite-ring balance. At zero field, $D_i=c_i^0-c_i^{*,0}$ and the radical is $c_i^0+c_i^{*,0}$, recovering the entire anchor. The messages specify Perron projectors; no rank-one approximation to finite-ring Gibbs marginals is used.

Here response means the logarithmic sensitivity of a stationary rate family to a static field coordinate. The exact kernel in \eqref{eq:chain-response} and its least possible row sensitivity are shown in Figure~\ref{fig:chain-response}. The field-count minimum in \eqref{eq:ring-minimum} and this tangent optimum are distinct: an even-ring antipodal derivative is zero, but the explicit family can still depend nonlinearly on that field.

\begin{figure*}[t]
\centering
\input{figures/chain_response.tex}
\caption{Exact zero-field rate sensitivity from the retained chain formulas, at $t=0.8$ and $v=0.7$. Left: the signed remote kernel $\rho_r$ in \eqref{eq:chain-response} on odd and even rings; the even antipode has zero derivative. The own-field value $\rho_0=-1$ is omitted from this panel. Right: the least possible $\ell^\infty$-to-supremum norm of the logarithmic rate derivative, $\sum_r|\rho_r|$, including the own-field contribution. It approaches $1+2|v|t/(1-t)=6.6$ although the exact minimum field count grows with $n$. Curves evaluate analytic formulas, not simulations or mixing estimates. A zero antipodal tangent does not establish nonlinear independence.}\label{fig:chain-response}
\end{figure*}

On the infinite line, the logarithmic rate response is
$u_{i,i+r}=v\sigma_it^r$ and $u_{i,i-r}=-v\sigma_it^r$ for $r\ge1$. The moment lower bound and the constructed upper bound have the same decay exponent. Thus the optimal rate-control response length at the zero-field anchor is $\xi=-1/\log(\tanh K)$ within the stated differentiable class. Appendix~\ref{app:chain} also proves that truncating the messages after $R$ iterations gives positive rates with field radius $R+1$ and a controlled local-observable stationarity defect. Converting that defect into a distance between invariant measures would require a separate stability estimate.

\section{Uniform local controls give a sector bound}\label{sec:sector}
Finite-volume existence in Theorem~\ref{thm:architecture} does not give volume-independent rate bounds or a common positive field cube. The following result specifies the additional hypotheses.

\begin{theorem}[Uniform sector estimate]\label{thm:sector}
Assume that stationary anchored rates respecting $B_i$ exist at every $h\in\{-a,0,a\}^V$, where $a>0$. Suppose
\begin{equation}\label{eq:uniform-assumptions}
\begin{gathered}
 |B_i|\le b,\qquad
 \max_j\#\{i:j\in B_i\}\le r_*,\\
 0\le c_i(\sigma;h)\le M,\qquad c_i^0(\sigma)\ge m>0,\\
 |\log\mu(\sigma^i)-\log\mu(\sigma)|\le E_*.
\end{gathered}
\end{equation}
Let $D=-(L_0+L_0^*)/2$ and $A=(L_0-L_0^*)/2$ in $L^2(\mu)$. On the mean-zero subspace,
\begin{equation}\label{eq:sector}
 \norm{D^{-1/2}AD^{-1/2}}\le C_{\rm sec}:=(2b+1)\Gamma,
\end{equation}
where one sufficient constant is
\begin{equation}\label{eq:congestion}
\begin{aligned}
 q_a&=\tfrac12+\frac{1}{2\sinh a},\\
 \Gamma&=4r_*4^b\frac{M}{m}
                 e^{b(E_*+a)}q_a^b.
\end{aligned}
\end{equation}
The net current admits a signed-cycle representation with active sites inside individual $B_i$, length at most $2b+1$, and absolute edge congestion at most $\Gamma s_e$.
\end{theorem}

The proof, given in Appendix~\ref{app:sector}, uses the symmetric three-point dual
$\lambda_s=\frac12E_0+s(E_a-E_{-a})/(4\sinh a)$, followed by a common rooted configuration tree for each tag. The support identity \eqref{eq:tagged} leaves only $b$ field-coordinate factors in each bound. A fixed output edge receives contributions from at most $r_*4^b$ tagged source edges, and their Gibbs weights differ by at most $e^{bE_*}$. These are the reasons the constant does not grow with the total number of sites. Cycle estimates for nonreversible dynamics are established machinery~\cite[Sec.~4]{LandimXu2016}; the field-localization step supplies the required bounded congestion here. Our operator-norm convention is \eqref{eq:sector}; squared sector inequalities elsewhere use different constants.

For real centered $f$, define its integrated stationary covariance by
$V_{L_0}(f)=\ip{f}{(-L_0)^{-1}f}_\mu$. Standard symmetric/skew resolvent algebra~\cite[Sec.~3.2]{DuncanLelievrePavliotis2016}, reproduced in Appendix~\ref{app:sector}, gives
\begin{equation}\label{eq:variance}
 \frac{\ip{f}{D^{-1}f}_\mu}{1+C_{\rm sec}^2}
 \le V_{L_0}(f)\le\ip{f}{D^{-1}f}_\mu.
\end{equation}
If the parameters in \eqref{eq:uniform-assumptions} are uniform over growing volumes, the comparison is uniform for any sequence of observables. The possible integrated-covariance improvement relative to the additive reversibilization is by a factor of at most $1+C_{\rm sec}^2$, uniformly in volume under these hypotheses. It does not compare total-variation mixing times, nonnormal spectral gaps, or the decay exponent of a specified physical observable.

\section{Discussion and scope}\label{sec:verification}
The independent-field requirement is central. It means that each coordinate can be changed while the others stay fixed, not merely that a uniform field can be varied. The northeast all-range uniform-field tangent problem remains open. The retained exact five-spin obstruction for a uniform field is narrower; it does not settle larger spin neighborhoods. The moment test is also silent on the noncentral anti-diagonal in two dimensions, and no minimal two-dimensional field-access architecture is established.

There are genuine reversible exceptions. At $v=0$, \eqref{eq:mixture} is reversible and has the local continuation $c_i^0e^{-h_i\sigma_i}$. At $K=0$, the directed rate is constant and the same continuation works. The field-count bound concerns exact target preservation at fixed $K>0$ and fixed $v\ne0$; it places no positive volume-independent lower bound on each distant sensitivity. No optimal critical response exponent, nonlinear optimality of the chain continuation, or acceleration theorem is claimed.

\subsection{Analytic and formal evidence}
The current criterion, sector estimate, spatial Ising arguments, and chain construction have analytic proofs in the text and appendices. The accepted Lean companion verifies the finite single-field identity and response-cost consequence in Lemma~\ref{lem:moment}; the model-specific nonzero moment remains an external input. Appendix~\ref{app:verification} states the exact formal scope and distinguishes supplied evidence from revision checks. The appendix also records later local Lean checks for three selected results.

\subsection{Open questions}
The most direct open questions are the northeast uniform-field tangent at unrestricted finite spin range, the existence of an exactly stationary two-dimensional continuation with decaying field dependence, and the true asymptotic behavior of $Q_z$ near criticality. A stable analogue of finite-field localization under approximate stationarity would address a different practical question: when can a small control neighborhood reproduce a target to useful accuracy? The chain construction gives one controlled example, but no general stability theorem follows from the exact signed transform.

\section*{Author contributions and AI assistance}
Mark Gladden conceived and directed the AbPh program at EQP AI, developed and operated its prototype research workflow, supervised the investigation and iterative criticism, and directed scoped formalization and manuscript preparation. OpenAI models contributed substantively to hypothesis formation, derivations and proof drafts, scientific code, literature comparison, criticism, Lean formalization, and writing. These contributions extend beyond language editing. The AI assessments and computational checks are research controls, not external human peer review. The author is responsible for evaluating the claims, confirming the attribution and disclosure, and approving any submission.

\section*{Acknowledgments and availability}
EQP AI supported the research through prototype development and computational access. The author acknowledges the cited mathematical methods and the contributors to Lean and mathlib. Citation does not imply participation in or endorsement of this work.

The research archive contains the editable manuscript and figures, scientific checking code and recorded outputs, retained analytic derivations, the accepted Lean sources and reports, and a comparison-source index with original URLs and version notes. A public archival URL or DOI has not yet been assigned.

\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{Bounded cycles, congestion, and integrated covariance}\label{app:sector}
We prove Theorem~\ref{thm:sector} with the constants in
\eqref{eq:congestion}. All operators below act on the finite space
$L^2(\mu)$, and inverse operators are restricted to its mean-zero subspace.
The argument needs the uniform bounds in \eqref{eq:uniform-assumptions};
finite-volume existence alone would not supply them.

\subsection{Localization with three field values}
Use the three-value functionals
\begin{equation}\label{eq:sector-duals}
 \lambda_s^{(3)}=\tfrac12E_0+
       \frac{s(E_a-E_{-a})}{4\sinh a},\qquad s\in\{-1,1\}.
\end{equation}
They satisfy
$\lambda_s^{(3)}[e^{th}]=\one_{\{s=t\}}$ for $t\in\{-1,1\}$,
$\lambda_+^{(3)}+\lambda_-^{(3)}=E_0$, and
$\|\lambda_s^{(3)}\|_{\infty\to\mathbb R}\le q_a$.
Apply $\Lambda_\tau=\bigotimes_j\lambda_{\tau_j}^{(3)}$ to the
unnormalized currents \eqref{eq:tilted-current}, and denote the resulting
currents by $J^\tau$. The same algebra as in \eqref{eq:tagged} gives
antisymmetry, zero divergence, $\sum_\tau J^\tau=J$, and the support
condition $\sigma=\tau$ outside $B_i$ whenever $J_i^\tau(\sigma)\ne0$.

Apply the outside-$B_i$ functionals first. They remove those coordinates
exactly, leaving only $|B_i|$ functionals to estimate. The remaining
Boltzmann factors have absolute value at most $e^{a|B_i|}$, and the
rates are at most $M$. Consequently
\begin{equation}\label{eq:sector-tag-bound}
 |J_i^\tau(\sigma)|\le
 M e^{ab}q_a^b\,[\mu(\sigma)+\mu(\sigma^i)].
\end{equation}
Here $(e^a q_a)^{|B_i|}\le(e^a q_a)^b$, since $e^a q_a>1$.
The estimate is therefore independent of $|V|$. Bounding the unrestricted
tensor norm before using its exact support would lose this property.

\subsection{One common tree for each tag}
Fix a total order of the sites. For each tag $\tau$, let $P_\sigma$ be the
oriented path from $\sigma$ to $\tau$ that flips the disagreeing coordinates
in this order. These paths belong to one rooted spanning tree: the parent
of a nonroot configuration is obtained by removing its first disagreement.
Choose one orientation of every configuration edge. For
$e=(\sigma,\sigma^i)$ define the closed chain
\begin{equation}\label{eq:sector-cone}
 W_e^\tau=e+P_{\sigma^i}-P_\sigma.
\end{equation}
After common tree edges cancel, this is either zero or one simple
fundamental cycle. If $J_e^\tau\ne0$, both endpoints agree with $\tau$
outside $B_i$. Both root paths, and hence the cycle, modify only spins in
$B_i$; their lengths are at most $b$. We retain the sufficient cycle-length
bound $2b+1$.

The common choice of paths is essential to the reconstruction:
\begin{equation}\label{eq:sector-reconstruct}
 \sum_e J_e^\tau W_e^\tau=J^\tau.
\end{equation}
Indeed, the coefficient of $P_\eta$ in the additional tree terms is the
current entering $\eta$ minus the current leaving it, which is zero.
Summing \eqref{eq:sector-reconstruct} over tags gives
$J=\sum_C w_C\chi_C$, with $C$ indexed by the nonzero tagged fundamental
cycles. Coefficients may have either sign. This construction represents the
net current and does not assert a positive cycle decomposition of the full
stationary directed flow.

\subsection{Absolute congestion without a volume factor}
Fix an output edge $e'=\{\eta,\eta^j\}$. If the cycle produced by a tagged
source $i$-edge contains $e'$, then $j\in B_i$. There are at most $r_*$ such
source centers. For each center, the source configuration and its tag both
agree with $\eta$ outside $B_i$. There are at most $2^b$ choices for each
inside $B_i$. Thus at most $r_*4^b$ tagged source edges contribute, and a
simple fundamental cycle traverses the output edge at most once.

Each source endpoint differs from $\eta$ at no more than $b$ sites.
Applying the single-flip bound in \eqref{eq:uniform-assumptions} along such
a sequence of flips gives
\[
 \mu(\sigma),\ \mu(\sigma^i)\le e^{bE_*}\mu(\eta).
\]
Combining this with \eqref{eq:sector-tag-bound} yields
\begin{equation}\label{eq:sector-absolute}
 \sum_{C\ni e'}|w_C|
 \le 2r_*4^b M e^{b(E_*+a)}q_a^b\mu(\eta).
\end{equation}
The symmetric conductance obeys
$s_{e'}\ge \frac m2\mu(\eta)$, so
\begin{equation}\label{eq:sector-congestion-final}
 \sum_{C\ni e'}|w_C|\le\Gamma s_{e'}.
\end{equation}
Only probabilities of configurations differing in a bounded set were
compared. No lower bound on the probability of an entire configuration,
uniform in the volume, is needed.

\subsection{The sector inequality and its normalization}
Write $\Delta_e f=f(e^+)-f(e^-)$ and
\[
 \mathcal E(f)=\ip{f}{Df}_\mu
       =\sum_{e\ {
m unoriented}}s_e(\Delta_e f)^2.
\]
For real $f,g$, stationarity and antisymmetry give the exact identity
\begin{equation}\label{eq:sector-bilinear}
 \ip{f}{Ag}_\mu=\frac12\sum_{e\ {
m once\ oriented}}J_e
       [f(e^-)g(e^+)-f(e^+)g(e^-)].
\end{equation}
For an oriented cycle $C$ of length $\ell$, denote the bracketed sum around
that cycle by $B_C(f,g)$ and put
$\mathcal E_C(f)=\sum_{e\in C}(\Delta_e f)^2$.
Subtracting a constant from either argument does not change $B_C$.
Subtract its value at one cycle vertex from each function. Path
Cauchy--Schwarz then bounds every remaining function value by
$\sqrt{\ell\mathcal E_C(f)}$, or the corresponding expression for $g$.
Writing the summand as $f(e^-)\Delta_e g-g(e^-)\Delta_e f$ and applying
Cauchy--Schwarz to each sum proves
\begin{equation}\label{eq:sector-cycle-estimate}
 |B_C(f,g)|\le2\ell
             \mathcal E_C(f)^{1/2}\mathcal E_C(g)^{1/2}.
\end{equation}
The factor $1/2$ in \eqref{eq:sector-bilinear} cancels the factor $2$ here.
With $\ell\le2b+1$, weighted Cauchy--Schwarz over the cycles and
\eqref{eq:sector-congestion-final} give
\begin{align}
 |\ip{f}{Ag}_\mu|
 &\le (2b+1)
 \Bigl(\sum_C|w_C|\mathcal E_C(f)\Bigr)^{1/2}
 \Bigl(\sum_C|w_C|\mathcal E_C(g)\Bigr)^{1/2}\notag\\
 &\le (2b+1)\Gamma\,
                  \mathcal E(f)^{1/2}\mathcal E(g)^{1/2}.
 \label{eq:sector-form}
\end{align}
This is the standard cycle-to-sector step; compare
Mathieu~\cite[Lemma~2.12]{Mathieu2006}. The present hypotheses supply its
bounded absolute congestion. Since $m>0$ makes the symmetric spin-flip
graph connected, $D$ is strictly positive on mean-zero functions.
Substituting $f=D^{-1/2}u$ and $g=D^{-1/2}v$ in
\eqref{eq:sector-form} proves \eqref{eq:sector}.

\subsection{Integrated covariance}
Set $\mathcal B=D^{-1/2}AD^{-1/2}$, so
$\mathcal B^*=-\mathcal B$ and $\|\mathcal B\|\le C_{\rm sec}$.
Factorization of $-L_0=D-A$ gives
\begin{equation}\label{eq:sector-resolvent}
 (-L_0)^{-1}=D^{-1/2}(I-\mathcal B)^{-1}D^{-1/2}.
\end{equation}
The symmetric part of the middle inverse is
\begin{equation}\label{eq:sector-symmetric-inverse}
 \frac{(I-\mathcal B)^{-1}+(I+\mathcal B)^{-1}}2
       =(I-\mathcal B^2)^{-1}.
\end{equation}
Because $-\mathcal B^2=\mathcal B^*\mathcal B$,
\[
 (1+C_{\rm sec}^2)^{-1}I
       \le (I-\mathcal B^2)^{-1}\le I.
\]
For a real centered $f$, its quadratic form sees only the symmetric part
of \eqref{eq:sector-resolvent}, proving \eqref{eq:variance}. This is the
finite-dimensional symmetric-resolvent argument used in nonreversible
variance comparisons~\cite[Lemma~3]{DuncanLelievrePavliotis2016}.
Equivalently, in the finite stationary chain,
\[
 V_{L_0}(f)=\int_0^\infty
       \E_\mu[f(X_0)f(X_t)]\,dt.
\]
Using the asymptotic-variance convention $2V_{L_0}(f)$ multiplies both sides
of the comparison by two. The result concerns integrated covariances
relative to the additive reversibilization. It supplies no comparison of
nonnormal spectral gaps or total-variation mixing times.

\subsection{A quantitative positive cube for square synthesis}
For completeness, a \emph{given reciprocal-square representation} in
Section~\ref{sec:architecture} with congestion
$\sum_{C\ni e}|w_C|\le\Gamma_\square s_e$ gives an explicit positive
cube. The constant $\Gamma_\square$ refers to that square representation;
it is not identified with the tree-cycle constant $\Gamma$ above.
Put $K_*=M(1+e^{E_*})/2$. Equation~\eqref{eq:aij} gives
$\sum_j|a_{ij}(\sigma)|\le\Gamma_\square K_*/2$.
If $\Gamma_\square>0$, choose
\[
 \delta=\log\!\left(1+\frac{m}{\Gamma_\square K_*}\right).
\]
For $\|h\|_\infty\le\delta$, the bracket in \eqref{eq:synthesis} differs
from $c_i^0$ by at most $m/2$, and hence
\[
 \frac m2e^{-\delta}\le c_i(\sigma;h)
       \le(M+m/2)e^\delta.
\]
For a zero-current representation, use $c_i^0e^{-h_i\sigma_i}$ instead.
This estimate retains the prescribed field reads. It does not establish
uniform spin locality from finite-volume square-span membership alone.

\section{From the infinite-plane moment to a mandatory torus diamond}\label{app:comparison}
This appendix proves the comparison estimate used in Theorem~\ref{thm:count}. It is a specialization of the classical Dobrushin comparison method, whose general formulation and provenance are reviewed in Ref.~\cite{RebeschiniVanHandel2014}.

Fix $K>0$ with $\delta_K=4\tanh K<1$. A one-site Ising conditional distribution changes in total variation by at most $\tanh K$ if one neighboring spin is changed. Indeed, if the contribution of the other neighbors to the dimensionless local field is $a$, the difference of the probabilities of spin $+1$ is
\[
 \frac{\tanh(a+K)-\tanh(a-K)}{2}\le\tanh K.
\]
The maximum occurs at $a=0$. Couple two heat-bath chains on a finite region $U$ with arbitrary boundary configurations $\omega,\omega'$, using common update sites and optimal Bernoulli couplings. At stationarity, their disagreement probabilities $d_x$ satisfy
\begin{equation}\label{eq:disagreement}
 d_x\le\tanh K\sum_{\substack{y\sim x\\y\in U}}d_y
       +\tanh K\,\#\{y\sim x:y\notin U\}.
\end{equation}
Existence of a stationary coupling is immediate in this finite setting. Iterating \eqref{eq:disagreement} expresses the bound as weighted paths reaching $U^c$. Paths have length at least $\dist(x,U^c)$ and at most four choices at each step, so
\begin{equation}\label{eq:pathcomparison}
 d_x\le\frac{\delta_K^{\dist(x,U^c)}}{1-\delta_K}.
\end{equation}
For any observable supported on $T\subseteq U$, telescoping the disagreements in its spin coordinates gives
\begin{equation}\label{eq:osccomparison}
 |\mu_U^\omega(f)-\mu_U^{\omega'}(f)|
 \le\sum_{x\in T}\osc_x(f)
       \frac{\delta_K^{\dist(x,U^c)}}{1-\delta_K},
 \quad
 \osc_x(f)=\sup_\sigma|f(\sigma^x)-f(\sigma)|.
\end{equation}
The bound is uniform in both boundary conditions, so it holds between any two mixtures of these conditional Gibbs laws. The heat-bath chains here establish an equilibrium comparison; they are not replacements for the directed generator.

Embed $U=[-m,m]^2$ into the torus, with $m=\lfloor L/2\rfloor-1$. There are no internal wraparound bonds. Conditioned outside $U$, the torus and infinite-volume Ising laws have the same finite-volume specifications, with potentially different boundary distributions. For $1\le\|z\|_1\le r<m$, the function $f=\sigma_0\sigma_zc_0^+$ has support contained in $\{0,z,E,N\}$ and
\[
 \|f\|_\infty\le e^{4K},\qquad
 \sum_{x\in\supp f}\osc_x(f)\le8e^{4K}.
\]
Every support site is at distance at least $\lfloor L/2\rfloor-r$ from $U^c$. Applying \eqref{eq:osccomparison} proves \eqref{eq:comparison}.

Since $a_K\ge e^{-4K}$ and $\beta_K\in(0,1)$, the infinite-volume sign theorem gives
$|M_z|\ge e^{-4K}\beta_K^r$ whenever $z$ is off the anti-diagonal and $1\le\|z\|_1\le r$. With the constants of \eqref{eq:radius}, the floor defining $R_L$ ensures, once it is positive,
\begin{equation}\label{eq:separation}
 C_K\delta_K^{\lfloor L/2\rfloor-R_L}
           \le\tfrac12\beta_K^{R_L}.
\end{equation}
This follows by taking logarithms:
$(a+b_K)R_L\le a\lfloor L/2\rfloor-\log(2C_K)$.
Thus the finite-torus error is at most half the lower bound, preserving the strict sign throughout the indicated diamond. For the mixed anchor, both the moment and its comparison error are multiplied by $v$; nonzero $v$ therefore does not change the mandatory set.

The diamond has $1+2r(r+1)$ lattice points. Its anti-diagonal contains $2\lfloor r/2\rfloor+1$ points; remove these and restore the origin, which is required by the positive activity. This gives \eqref{eq:fieldcount}. Finally,
\begin{equation}\label{eq:asymptoticcount}
 \frac{R_L}{L}\longrightarrow
       \eta_K:=\frac{a}{2(a+b_K)}>0,\qquad
 \liminf_{L\to\infty}\frac{N_L}{L^2}\ge2\eta_K^2>0.
\end{equation}
In particular $1\le R_L<m$ eventually, as required above. These estimates do not extend the extensive field count outside the displayed Dobrushin regime.

\section{An exact continuation of the directed chain}\label{app:chain}
This appendix proves Theorem~\ref{thm:chain}. Indices are taken modulo
$n\ge3$, with $\alpha>0$, $0<K<\infty$, and $p\in[0,1]$ as in
\eqref{eq:chainrate}. Write $t=\tanh K$, $\gamma=2t/(1+t^2)$ and
$v=1-2p$. The construction also includes $v=0$, when it reduces to a
reversible continuation. Let $c_i^{*,0}$ be the zero-field adjoint rate,
obtained by replacing $p$ with $1-p$, and put
\begin{equation}\label{eq:app-chain-anchor}
 \begin{aligned}
 S_i&=\tfrac12(c_i^0+c_i^{*,0}),&
 A_i&=\tfrac12(c_i^0-c_i^{*,0}),\\
 m&=\tfrac\alpha2(1-\gamma),&
 M&=\tfrac\alpha2(1+\gamma).
 \end{aligned}
\end{equation}
Thus $m\le c_i^0,c_i^{*,0}\le M$ and
$2A_i=(\alpha\gamma v/2)\sigma_i(\sigma_{i-1}-\sigma_{i+1})$.
The adjoint relation is pointwise:
\[
 c_i^{*,0}(\sigma)
 =\frac{\mu_0(\sigma^i)}{\mu_0(\sigma)}c_i^0(\sigma^i),\qquad
 \frac{\mu_0(\sigma^i)}{\mu_0(\sigma)}
 =e^{-2K\sigma_i(\sigma_{i-1}+\sigma_{i+1})}.
\]
It can be checked separately when the two neighboring spins agree or
disagree. In the first case the rate does not depend on $p$; in the
second the Gibbs ratio is one and flipping the central spin exchanges
the roles of $p$ and $1-p$. We preserve this entire anchor, including
its symmetric part, rather than only prescribing a stationary current.
The endpoints $p=0$ and $p=1$ cause no loss of positivity at finite $K$:
the lower bound $m$ is still strictly positive. The limits $K\to\infty$
and $n\to\infty$ will therefore be kept distinct.

\subsection{Periodic messages and the conditional balance identity}
Set $F(x)=\operatorname{atanh}(t\tanh x)$. The equations
\begin{equation}\label{eq:app-chain-messages}
 U_i=F(h_{i+1}+U_{i+1}),\qquad
 W_i=F(h_{i-1}+W_{i-1})
\end{equation}
have unique solutions. Indeed, $|F(x)|\le K$ and
\begin{equation}\label{eq:app-chain-contraction}
 0<F'(x)=\frac{t(1-\tanh^2x)}{1-t^2\tanh^2x}\le t<1.
\end{equation}
Each message map is therefore a contraction in the supremum norm.
Iteration from zero has error at most $Kt^R$ after $R$ steps.
The Jacobian of the fixed-point map has norm at most $t$, so the analytic
implicit function theorem makes the solutions real analytic at every
$h\in\R^n$. These are deterministic functions of the external fields;
no additional dynamical state is introduced.
Uniqueness makes the local analytic solutions agree wherever their
domains overlap, so the construction applies to every finite real field
pattern. Their computation may nevertheless require remote field
values. The contraction will quantify that dependence; it does not
turn it into exact finite field support.

Let $H_i=h_i+W_i$. For $a,b\in\{-1,1\}$ define
\begin{equation}\label{eq:app-chain-edge-function}
 f_i(a,b;h)=e^{U_i a-Kab}
       \frac{\cosh(H_i+Kb)}{\cosh(H_i+U_i)},
 \qquad \eta=-\frac{\alpha v}{\cosh(2K)},
\end{equation}
and set
\begin{equation}\label{eq:app-chain-imbalance}
 D_i(\sigma;h)=\eta\bigl[
 f_{i-1}(\sigma_{i-1},\sigma_i;h)
       -f_i(\sigma_i,\sigma_{i+1};h)\bigr].
\end{equation}
The sum of these imbalances telescopes to zero. We also need their
antisymmetry with respect to the conditional Gibbs weights.

Introduce the strictly positive transfer matrices and their cyclic products
\begin{equation}\label{eq:app-chain-transfer}
 \mathsf W_i(a,b)=e^{Kab+h_{i+1}b},\qquad
 \mathsf T_i=\mathsf W_i\mathsf W_{i+1}\cdots\mathsf W_{i-1}.
\end{equation}
Every $\mathsf W_i$ is invertible for $K>0$. A strictly positive
$2\times2$ matrix $T$ has two distinct eigenvalues, since its discriminant is
$(T_{11}-T_{22})^2+4T_{12}T_{21}>0$. Let $\mathsf P_i$ be the
projector onto the Perron eigenvalue of $\mathsf T_i$.
The similarity relation
$\mathsf T_i\mathsf W_i=\mathsf W_i\mathsf T_{i+1}$ implies
\begin{equation}\label{eq:app-chain-intertwining}
 \mathsf P_i\mathsf W_i=\mathsf W_i\mathsf P_{i+1}.
\end{equation}
The positive right and left Perron vectors can be chosen proportional to
$\boldsymbol r_i(a)=e^{U_i a}$ and
$\boldsymbol\ell_i(a)=e^{H_i a}$: multiplication by a transfer matrix
reduces these assertions to \eqref{eq:app-chain-messages}. Thus
$\mathsf P_i=\boldsymbol r_i\boldsymbol\ell_i^{\mathsf T}/
(\boldsymbol\ell_i^{\mathsf T}\boldsymbol r_i)$.
Writing $\mathsf B_i=\mathsf P_i\mathsf W_i$, entrywise division gives
$\mathsf B_i(a,b)/\mathsf W_i(a,b)=f_i(a,b;h)$.
More explicitly, summing over $b$ in
$\mathsf W_i\boldsymbol r_{i+1}$ gives
$2\cosh(h_{i+1}+U_{i+1}+Ka)$, a positive constant times
$e^{U_i a}$. The analogous left-vector calculation uses the second
message equation. Iteration around the ring therefore gives positive
eigenvectors of the cyclic product, identifying the Perron eigenspace.
In the quotient defining $f_i$, the sum over the left-vector index is
$2\cosh(H_i+Kb)$, while its normalization is
$2\cosh(H_i+U_i)$; the explicit field factor at $i+1$ cancels.
Equation~\eqref{eq:app-chain-intertwining} consequently yields
\begin{equation}\label{eq:app-chain-conditional-sum}
 \begin{aligned}
 \mathsf B_{i-1}\mathsf W_i&=\mathsf W_{i-1}\mathsf B_i,\\
 \sum_{s=\pm1}\mathsf W_{i-1}(a,s)\mathsf W_i(s,b)
       [f_{i-1}(a,s;h)-f_i(s,b;h)]&=0.
 \end{aligned}
\end{equation}
For fixed outside spins, the product of transfer entries is proportional
to the conditional Gibbs weight of $\sigma_i=s$. Hence, with
$r_i^h(\sigma)=\mu_h(\sigma^i)/\mu_h(\sigma)$,
\begin{equation}\label{eq:app-chain-skew}
 \sum_iD_i(\sigma;h)=0,\qquad
 D_i(\sigma;h)+r_i^h(\sigma)D_i(\sigma^i;h)=0.
\end{equation}
These are exact identities on the finite ring. The messages specify
Perron projectors; they need not give its exact Gibbs marginals.
In particular, the partition function is $\operatorname{tr}\mathsf T_i$
and retains both eigenvalues. No rank-one marginal approximation enters
\eqref{eq:app-chain-conditional-sum}.

At zero field the messages vanish and
\begin{equation}\label{eq:app-chain-zero}
 f_i(a,b;0)=\cosh K\,e^{-Kab}
           =\cosh^2K(1-tab),\qquad D_i(\sigma;0)=2A_i.
\end{equation}

\subsection{Positive completion and volume-uniform bounds}
Define
\begin{equation}\label{eq:app-chain-traffic}
 g_i(\sigma;h)=\sqrt{c_i^0(\sigma)c_i^{*,0}(\sigma)}
                         e^{-h_i\sigma_i},
 \qquad
 c_i(\sigma;h)=\frac{D_i+\sqrt{D_i^2+4g_i^2}}{2}.
\end{equation}
The adjoint identity for the anchor gives
$g_i(\sigma^i;h)=g_i(\sigma;h)/r_i^h(\sigma)$.
Together with \eqref{eq:app-chain-skew}, this proves
\begin{equation}\label{eq:app-chain-rate-balance}
 c_i(\sigma;h)-r_i^h(\sigma)c_i(\sigma^i;h)=D_i(\sigma;h).
\end{equation}
Indeed, after the central flip the radical in
\eqref{eq:app-chain-traffic} is divided by $r_i^h>0$ while the sign of
$D_i$ is reversed. Subtracting the two directed rates with their Gibbs
ratio leaves exactly $D_i$. This is the reason that a telescoping
imbalance alone would not suffice: it must also satisfy the conditional
identity in \eqref{eq:app-chain-skew}.
Summing proves stationarity of $\mu_h$. Since $g_i>0$, the rates are
strictly positive. At zero field the square root is
$c_i^0+c_i^{*,0}$, so the full anchor is recovered. All expressions are
real analytic, and their spin dependence is restricted to
$\sigma_{i-1},\sigma_i,\sigma_{i+1}$.

The inequality $|\log\cosh x-\log\cosh y|\le|x-y|$ and the message
bounds give $0<f_i\le e^{4K}$. Thus $|D_i|\le d_*:=2|\eta|e^{4K}$.
On a field cube $|h_j|\le H$, we have
$me^{-H}\le g_i\le Me^H$. The rate in
\eqref{eq:app-chain-traffic} is increasing in both $D_i$ and $g_i$, giving
\begin{equation}\label{eq:app-chain-rate-bounds}
 0<m_H:=\frac{\sqrt{d_*^2+4m^2e^{-2H}}-d_*}{2}
 \le c_i\le
 \frac{d_*+\sqrt{d_*^2+4M^2e^{2H}}}{2}=:M_H.
\end{equation}
These constants are independent of $n$. For $v=0$, $D_i=0$ and the
construction becomes $c_i^0e^{-h_i\sigma_i}$.

\subsection{Exponential dependence on distant fields}
For $j\ne i$ let $r=j-i\pmod n$ lie in $\{1,\ldots,n-1\}$.
Differentiating the message equations and summing the paths that make
repeated circuits of the ring gives
\begin{equation}\label{eq:app-chain-message-tails}
 0\le\partial_{h_j}U_i\le\frac{t^r}{1-t^n},\qquad
 0\le\partial_{h_j}W_i\le\frac{t^{n-r}}{1-t^n}.
\end{equation}
For $j=i$, both bounds are $t^n/(1-t^n)$.
Each of $|\partial_U\log f|$ and $|\partial_H\log f|$ is at most two.
The two edge functions in $D_i$ contribute four message paths and,
possibly, the direct field $h_{i-1}$. Every such contribution has length
at least $d(i,j)-1$. Since $n\ge3$, a common bound is
\begin{equation}\label{eq:app-chain-tail-constant}
 |\partial_{h_j}D_i|\le C_*t^{d(i,j)-1},\qquad
 C_*:=\frac{10|\eta|e^{4K}}{1-t^3}.
\end{equation}
For fixed $g>0$, the map
$D\mapsto(D+\sqrt{D^2+4g^2})/2$ has derivative between zero and one.
Also $g_i$ is independent of $h_j$ for $j\ne i$. This proves
\eqref{eq:chain-tail}, and on the bounded cube gives
$|\partial_{h_j}\log c_i|\le(C_*/m_H)t^{d(i,j)-1}$.
The absolute-rate derivative bound is uniform over all real field
patterns; its logarithmic counterpart uses the positive lower rate bound.
To see the constant explicitly, the four message contributions are each
bounded by $2e^{4K}t^{d(i,j)-1}/(1-t^n)$ before multiplication by
$|\eta|$. The possible direct contribution costs another $2e^{4K}$;
it occurs only when $d(i,j)=1$. Replacing $1-t^n$ by the smaller
$1-t^3$ gives the displayed factor ten. This estimate deliberately
keeps a common constant rather than optimizing individual separations.

\subsection{Exact tangent and simultaneous norm optimality}
Here are explicit derivatives sufficient to check
\eqref{eq:chain-response}. At zero field $F'(0)=t$. For a fixed $j$,
write $\mathcal U_i=\partial_{h_j}U_i|_0$ and
$\mathcal V_i=\partial_{h_j}(h_i+W_i)|_0$. Then
\begin{equation}\label{eq:app-chain-message-derivatives}
 \begin{array}{c|cc}
 r=j-i\pmod n&\mathcal U_i&\mathcal V_i\\ \hline
 0&t^n/(1-t^n)&1/(1-t^n)\\
 1\le r<n&t^r/(1-t^n)&t^{n-r}/(1-t^n)
 \end{array}
\end{equation}
The self-field entry includes paths that return to their starting site
after a full circuit. In particular, $\mathcal U_i$ is not zero when
$j=i$, and $\mathcal V_i$ contains both the direct field derivative and
all returning paths. Keeping these terms is necessary for the local
response $\rho_0=-1$.
Direct differentiation of \eqref{eq:app-chain-edge-function} gives
\begin{equation}\label{eq:app-chain-edge-derivative}
 \left.\partial_{h_j}f_i(a,b;h)\right|_0
 =\cosh^2K\bigl[a(\mathcal U_i-t^2\mathcal V_i)
                  +tb(\mathcal V_i-\mathcal U_i)\bigr].
\end{equation}
Set $k_0=0$ and $k_r=(t^r-t^{n-r})/(1-t^n)$ for $1\le r<n$.
For $r\ne0$, substituting \eqref{eq:app-chain-message-derivatives}
into the two edge terms gives
\begin{equation}\label{eq:app-chain-imbalance-derivative-remote}
 \begin{aligned}
 \left.\partial_{h_j}D_i\right|_0
 &=\eta\cosh^2K\,k_r
       [t(\sigma_{i-1}+\sigma_{i+1})-(1+t^2)\sigma_i]\\
 &=2v\sigma_iS_i k_r.
 \end{aligned}
\end{equation}
For $r=0$ the same substitution gives
$\partial_{h_i}D_i|_0=-\sigma_iD_i(0)$.
Using $c_i=g_i\exp[\operatorname{arsinh}(D_i/(2g_i))]$, we obtain
\begin{equation}\label{eq:app-chain-log-derivative}
 \partial_{h_j}\log c_i
 =-\one_{\{j=i\}}\sigma_i+
 \frac{\partial_{h_j}D_i+\one_{\{j=i\}}\sigma_iD_i}
      {\sqrt{D_i^2+4g_i^2}}.
\end{equation}
At zero the denominator is $2S_i$. The preceding identities prove
$\partial_{h_j}\log c_i|_0=\sigma_i\rho_{j-i}$ with the kernel
in \eqref{eq:chain-response}.

For completeness, the anchor activity is
\begin{equation}\label{eq:app-chain-activity}
 a_n:=\E_{\mu_0}c_i^0
 =\frac\alpha2\frac{(1-t^2)(1-t^n)}{(1+t^2)(1+t^n)}.
\end{equation}
This follows from $a_n=\alpha(1-\gamma C_1)/2$.
Equation~\eqref{eq:chainmoments} then gives $-M_r/a_n=\rho_r$
for $r\ne0$, while the ratio at $r=0$ is $-1$.
For any differentiable positive stationary continuation, irrespective of
its spin support, \eqref{eq:logresponse} therefore becomes
\begin{equation}\label{eq:app-chain-norm-bound}
 \E_{\nu_i}[\sigma_i u_{ij}]=\rho_{j-i},\qquad
 |\rho_{j-i}|\le\E_{\nu_i}|u_{ij}|
                \le\norm{u_{ij}}_{L^q(\nu_i)},\quad 1\le q\le\infty.
\end{equation}
Our tangent attains equality for every coordinate and every $q$.
Equality at $q=2$ forces $u_{ij}=\sigma_i\rho_{j-i}$ by the equality
case of Cauchy--Schwarz; equality at $q=\infty$ forces the same conclusion
because the probability $\nu_i$ has full support. This is uniqueness of
the minimizing derivative, not of the nonlinear continuation.

The argument also applies to a field direction $a\in\R^n$ by linearity,
with lower bound $|\sum_j\rho_{j-i}a_j|$. Consequently the least possible
operator norm from field $\ell^\infty$ to the supremum norm of the
logarithmic rate derivative is
\begin{equation}\label{eq:app-chain-row-sensitivity}
 \sum_j|\rho_{j-i}|=1+|v|\sum_{r=1}^{n-1}|k_r|.
\end{equation}
Choose $a_j$ with the signs of $\rho_{j-i}$ for the lower bound; the
constructed tangent attains it. These claims concern first-order
sensitivity at the anchor. They do not optimize nonlinear response or
mixing. An even-ring antipodal derivative vanishes, but the nonlinear
family can still depend on that field.
The lower bound by itself would not establish this simultaneous
attainment. It imposes only one scalar moment on each proposed rate
derivative and does not ensure compatibility with the complete master
equation, still less integration to a positive field family. Here the
conditional transfer identity and positive completion supply that
compatibility for every field pattern. The minimization is in the
activity-weighted norms stated above, not in an unweighted norm of
absolute rate changes.

\subsection{The infinite line and the sharp response length}
For a fixed bounded environment $h\in\ell^\infty(\Z)$,
\eqref{eq:app-chain-messages} again defines contractions on bounded
message sequences. The resulting rates retain the bounds
\eqref{eq:app-chain-rate-bounds} and three-spin dependence.
Approximate $h$ on increasing intervals by periodic environments.
Message contraction gives convergence on every fixed window.
The periodic environments need not converge to $h$ in the supremum
norm: agreement on growing windows and the geometric suppression of
boundary messages are sufficient. Boundary spin conditions initially
produce messages in $[-K,K]$, whose influence contracts as they are
transported through the common interior environment.
The same contraction applied to boundary messages gives the unique
one-dimensional Gibbs law for $h$ and local convergence of the periodic
Gibbs laws. A cylinder observable involves only finitely many rates,
so finite-ring stationarity passes to the limit. Bounded finite-range
spin rates define the usual spin-flip process, for which this Gibbs
law is stationary. No infinite-volume mixing estimate is asserted.

At zero field, the response is
\begin{equation}\label{eq:app-chain-line-response}
 u_{ii}=-\sigma_i,\qquad
 u_{i,i+r}=v\sigma_it^r,\qquad
 u_{i,i-r}=-v\sigma_it^r\quad(r\ge1).
\end{equation}
For a bounded direction $a$ its derivative is the absolutely convergent sum
\begin{equation}\label{eq:app-chain-line-direction}
 \sigma_i\left[-a_i+v\sum_{r\ge1}t^r(a_{i+r}-a_{i-r})\right].
\end{equation}
The moment lower bound passes to the line for single-site perturbations
whenever differentiation and stationary expectation can be interchanged.
Supremum-norm differentiability of the rate suffices and holds here. The derivative of the message map has operator norm at most $t$, so its fixed-point derivative equation has an inverse bounded by $(1-t)^{-1}$. The convergent derivative series gives the displayed kernel.
For $v\ne0$ this bound excludes a uniform response estimate
$Ce^{-\lambda r}$ with $\lambda> -\log t$; the construction attains the
exponent $-\log t$. Its response length equals the zero-field equilibrium
correlation length $\xi=-1/\log t$. The minimum row sensitivity is
$1+2|v|t/(1-t)$, finite at fixed $K$ but divergent as $K\to\infty$.
For an alternative continuation admitting a bounded linear response map
on field $\ell^\infty$, its operator-norm lower bound follows already
by taking directions of finite support with the signs of the response
kernel, and then increasing that support. The geometric series in
\eqref{eq:app-chain-line-direction} gives a map attaining this bound.
These are control-sensitivity statements, not temperature-uniform
resource bounds or acceleration results.

\subsection{A finite-field-radius approximation}
Replace $U,W$ by $R$ simultaneous iterations from zero, for an integer
$R\ge0$, in \eqref{eq:app-chain-edge-function}--\eqref{eq:app-chain-traffic},
and call the rates $c_i^{(R)}$. They remain positive, recover the anchor
at $h=0$, and use fields only within radius $R+1$. Their spin support is
unchanged. The message errors are at most $Kt^R$; throughout the
intervening message rectangle, $f\le e^{4K}$ and its two partial
derivatives have magnitude at most $2e^{4K}$. There are two edge terms
in $D_i$, and the positive completion is one-Lipschitz in $D_i$ at fixed
$g_i$. Therefore
\begin{equation}\label{eq:app-chain-truncation}
 \sup_{i,\sigma,h}|c_i^{(R)}-c_i|
       \le 8|\eta|Ke^{4K}t^R=: \varepsilon_R.
\end{equation}
For an observable $f$, let
$\osc_i(f)=\sup_\sigma|f(\sigma^i)-f(\sigma)|$.
Exact stationarity of the untruncated rates implies
\begin{equation}\label{eq:app-chain-defect}
 |\E_{\mu_h}L_h^{(R)}f|
       \le\varepsilon_R\sum_i\osc_i(f).
\end{equation}
This holds for all observables on a finite ring and for cylinder
observables on the line. The truncated rates need not satisfy the
conditional balance identity. Equation~\eqref{eq:app-chain-defect}
controls the target's local-observable stationarity defect; it supplies
no distance between invariant laws without a separate stability estimate.
Although the truncated $D_i$ still telescope, their flip covariance
can fail, so it would be incorrect to infer exact stationarity from
that telescoping alone. The estimate instead subtracts the exact
generator inside the stationary expectation and bounds each remaining
rate error separately. For a cylinder observable, the sum is finite,
which also explains why the same estimate passes directly to the line.

\section{Verification and supporting evidence}\label{app:verification}
\subsection{Accepted finite-spin formal scope}
The two accepted modules in the earlier formal companion, \texttt{C138SingleSpinTiltWitness} and \texttt{C138FiniteAmplitudeRateResponse}, formalize finite Boolean-spin configurations, the actual single-spin generator, and weak stationarity for every observable. From nonnegative normalized spin-symmetric weights and anchor stationarity they derive the single-spin moment, evaluate the literal one-field exponential partition function as $\cosh s$, and prove target normalization. They then establish the ignored-field drift \eqref{eq:ignored-drift}, the signed rate-change identity and cost inequality \eqref{eq:cost}, and nonstationarity when the field and literal moment are nonzero.

The nonzero northeast moment is an explicit external input to that formal application. The accepted modules do not prove Theorems~\ref{thm:architecture}, \ref{thm:sector}, \ref{thm:ne}, \ref{thm:count}, or \ref{thm:chain}. They do not formalize the mixed-anchor moment relation, reflection and strictness, Gibbs-state classification, limiting arguments, Dobrushin comparison, an entire field-indexed family, or construction of an invariant semigroup. The generic algebra allows real rate arrays; physical applications here use nonnegative rates. These are limits of formal coverage, not absent analytic arguments in the sections and appendices above.

The supplied accepted build records report two passing modules and thirteen axiom-audit declarations using only the standard foundations \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The earlier manuscript review inspected the supplied sources and receipts without rerunning Lean. The finite-amplitude cost statement is an extension already present in that supplied companion, rather than new science introduced during manuscript preparation.

\paragraph{Lean coverage update.} Subsequent local Lean checks verify the reciprocal-square architecture and synthesis in Theorem~\ref{thm:architecture}, the induced-component Walsh criterion and its physical moment, and the sharp simultaneous odd- and even-ring field-access count in Eq.~\eqref{eq:ring-minimum}. This selection concerns the finite architecture and the stated directed-ring count. The separate square-lattice, sector-estimate and chain-response arguments retain their analytic proofs. These checks were performed locally. No hosted verification is claimed for this coverage update.

\subsection{Computational and review evidence}
Exact finite calculations check the field transform, current reconstruction, reciprocal-square synthesis, chain moments, reflected energies, conditional balances, field-probe identities, and the radius/count formulas. Separate row-transfer calculations check the free-box sign pattern; high-precision calculations test the nonlinear chain rates. These are implementation checks and finite examples, not proofs of the all-volume statements. The package preserves the supplied scientific code and outputs separately from fresh revision checks, including a deterministic six-spin nonuniform-field balance and tangent check. These finite checks do not enlarge the analytic or formal scope.

The earlier three-blind assessment supplied for this lineage concerns only the Original and first extension. The later bounded review concerns the joined finite formal statements. Neither is represented as an external human review of this complete manuscript. The present AI assessment reexamined the analytic arguments and relevant comparison literature; it is not external human peer review.

\clearpage

\par\smallskip\noindent\textit{Manuscript license.} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Copyright \textcopyright\ 2026 Mark Gladden.
\end{document}